\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Branches and Thickening in Reconstruction from Projections}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Branches and Thickening in Reconstruction from Projections},
  pdfkeywords={Projection closure, conormal spaces, inseparability, monomial curves, jet schemes}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\nn}{\mathfrak n}
\newcommand{\kp}{\kappa_{\rm pt}}
\newcommand{\ks}{\kappa_{\rm sch}}
\newcommand{\kg}{\kappa_{\rm gen}}
\newcommand{\kk}{k_0}
\newcommand{\red}{\mathrm{red}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\ins}{\mathrm{insep}}
\newcommand{\eps}{\varepsilon}
\newcommand{\barF}{\overline F}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\Supp}{Supp}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\taglink}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Branches and Thickening in\\Reconstruction from Projections}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Given an integral scheme in a product, we impose the equations
of its closed images on all sets of at most $k$ coordinate blocks.
The resulting scheme can acquire extra components or retain
a thickening of the original scheme.
For a finite extension generated by coordinate fields,
we give an exact test combining geometric points with a quotient
of spaces of absolute differentials. We obtain a sharp bound on
the number of blocks required and an optimal uniform period for
a counting test over finite fields.
If the original scheme has dimension $d$ and $k>d$, all
$d$-dimensional components of the reconstruction have the same
projection dimensions. Over a perfect field a single finite
étale description applies to all of them on a common dense open.
Even when the reduced scheme and the generic local ring are
correct, detection can require arbitrarily high jets.
For every $k\ge2$ and $D\ge k$ we construct an integral monomial
curve in $k+1$ coordinates for which the first separating jet
order is $D$, and compute the exact gap in finite-field jet counts.
\end{abstract}



\section{What can a projection miss?}\label{sec:intro}

Over any field $K$ consider the monomial curve
\[
                  (x,y,z)=(t^5,t^6,t^7).
\]
Its three plane images impose $y^5=x^6$, $z^5=x^7$ and
$z^6=y^7$. These equations recover every geometric point of the
curve. They even give the same first-order jets over every field
extension. But the curve satisfies $y^2=xz$, and
$(0,\eps,0)$ over $K[\eps]/(\eps^3)$ passes all three plane
tests while violating this equation. What determines the first
order at which a discrepancy appears?

The number $k$ of coordinates examined together is the
\emph{arity} of the test. The jet order $r$ measures the
infinitesimal precision of the observation. In this example
the pair tests have $k=2$ and the first discrepancy occurs
at $r=2$. Theorem C keeps $k$ fixed while prescribing that
first order arbitrarily far out. We first isolate the two
sources of failure, extra points and excess thickness.

\subsection{Two reconstruction problems}

For a finite extension $L/F$ generated by intermediate fields
$L_1,\ldots,L_m$ with $m\ge1$, the coordinates are the maps
$\Spec L\to\Spec L_i$ over the common base $\Spec F$. For
$J\subseteq[m]=\{1,\ldots,m\}$ let $L_J$ be the compositum of
the indicated fields, with $L_\varnothing=F$. Write
$A_J=\bigotimes_{i\in J} L_i$ with all tensor products over $F$,
and let $I(J)$ be the kernel of multiplication $A_J\to L_J$.
The algebra of the order-$k$ projection closure is
\begin{equation}\label{eq:bk}
 A=A_{[m]},\qquad B_k=A\Big/\sum_{1\le |J|\le k} I(J)A
                \qquad(1\le k\le m).
\end{equation}
The map $B_k\to L$ is onto. For a fixed algebraic closure
$\barF$ of $F$, let $\kp$ be the least $k$ for which this map
induces equality on $\barF$-points and $\ks$ the least $k$
for which it is an isomorphism.

\begin{mainA}[Finite extensions]
Let $h$ be the dimension over $L$ of the space of Kähler
differentials $\Omega_{L/F}$. Let $\tau$ be the least $|D|$
such that $L/L_D$ is separable. Then
\begin{equation}\label{eq:main}
 \kp\le\ks\le\min\{m,\max(\kp,\tau+1)\}
       \le\min\{m,\max(\kp,h+1)\}.
\end{equation}
The bounds are sharp even when both obstructions occur together.
For each $k$, the map $B_k\to L$ is an isomorphism exactly when
it induces equality on geometric points and the conormal quotient
in Theorem~\ref{th:absolute} vanishes.
\end{mainA}

The second problem uses an integral closed subscheme $X$ of a
product of $m$ separated schemes of finite type over a field $K$.
Write $Y_J$ for the closed image of $X$ in the indicated product,
with its reduced structure. This is the scheme-theoretic image
since $X$ is integral. Replace the ambient factors by their
singleton images $Y_i$ and put $Y=\prod_K Y_i$. We use
$Y_\varnothing=\Spec K$. In $Y$ let
\begin{equation}\label{eq:Z}
 Z_k=\bigcap_{1\le |J|\le k}\pr_J^{-1}(Y_J)
       \qquad(1\le k\le m),
\end{equation}
where intersections are scheme-theoretic. Thus
$X=Z_m\subseteq Z_{m-1}\subseteq\cdots\subseteq Z_1=Y$.
Projecting only the rational points can give a different test.
Let $\kg$ be the least $k$ for which $Z_k$ agrees with $X$ on
an ambient open neighborhood of the generic point of $X$.

\begin{mainB}[Top-dimensional branches]
Let $d=\dim X$. For $k>d$, $\dim Z_k=d$. Every $d$-dimensional
component of $Z_k$, taken with its reduced structure, has the same
projection dimensions as $X$ on \emph{every} coordinate set and
the same closed images on all tested sets.

One can choose a set $B$ of at most $d$ blocks and a dense open
$U\subseteq Y_B$ such that $X$ and all $Z_k$ with $k>d$
are finite flat over $U$ after restriction. Every
$d$-dimensional component meets the inverse image of $U$.
If $K$ is perfect, one can make these maps finite étale,
with $X$ open and closed in each $Z_k$ over $U$. In particular
$\kg\le\min(m,d+1)$ over a perfect field.
\end{mainB}

Even a discrepancy confined to one closed point can be hard
to detect. A jet of order $r$ over $E/K$ is a point over
$E[\eps]/(\eps^{r+1})$. Its center is obtained by setting
$\eps=0$. Write $J_r(X)$ for the jet scheme and $J_r(X)_x$
for its fiber at a rational center $x$.

\begin{mainC}[Arbitrarily late detection]
Given $k\ge2$ and $D\ge k$, over any field $K$ there is an
integral monomial curve $X\subset\A^{k+1}_K$ with
$(Z_k)_{\red}=X$ and $Z_k=X$ away from the origin.
For every local Artinian $K$-algebra $R$ whose maximal ideal
$\nn$ satisfies $\nn^D=0$, the point sets $Z_k(R)$ and $X(R)$ coincide.
The first separating jet order over every extension field is $D$.
For an extension $E/K$ with $|E|=Q<\infty$, the difference is
\begin{equation}\label{eq:gap}
  |J_D(Z_k)(E)|-|J_D(X)(E)|=(Q-1)Q^{(k+1)D-1}.
\end{equation}
\end{mainC}

\subsection{Relation to earlier work}

\paragraph{Finite extensions.}
The set-theoretic projection problem is developed in
\cite{LiFound}. In the homological formulation
\cite{LiDerived}, exactness of ordinary closure is a condition
on degree zero. Our question is which projected equations
already give that exactness. For $k=1$ our local invariant
is the embedding dimension of a localized tensor product.
Regularity and embedding dimension for such rings are studied
by Bouchiba and Kabbaj \cite{BKreg,BKdim}.
Schröer \cite[Proposition~2.1]{Schroer} computes a geometric
embedding dimension after purely inseparable base extension,
and Maddock \cite{Maddock} studies its behavior on geometric
generic fibers. Our calculation in Sections~\ref{sec:finite}--\ref{sec:arity}
tracks the effect of every projected ideal on a specified local
factor, keeping the contributions from the other factors separate.
Section~\ref{sec:count} turns the two tests into counts of points
and first-order lifts on a common open.

\paragraph{Components.}
Coordinate ranks and circuit polynomials are basic data of
algebraic matroids \cite{Rosen}. Bollen, Draisma and
Pendavingh \cite{BDP} study tangent representations in positive
characteristic. Section~\ref{sec:global} compares ranks across
distinct irreducible components. This comparison allows one
choice of base for all top-dimensional components. It also
explains why testing generic equality along $X$ alone can
miss other components.

\paragraph{Infinitesimal detection.}
For monomial curves the pair equations are the circuit binomials.
The identity of radicals for circuit and toric ideals is classical
\cite{ES}, as is the possibility of embedded primes \cite{BJT}.
Local jet schemes and their supports enter the closure operations
of de Fernex, Ein and Ishii \cite{DEI}. Mallory \cite{Mallory}
studies detection by arcs. Chen and Zuo \cite[Definition~6.5]{CZ}
define a jet index for an ideal with Artinian quotient.
Our invariant compares a given curve and its projection closure.
Section~\ref{sec:jets} prescribes their first separating order
under the additional constraint that the larger scheme must be
defined by the actual projections of the smaller one.
We prove equality of the low-order fibers at the origin as
schemes. Equality of the full jet schemes would be stronger,
since constant jets already retain the underlying closed immersion.

\section{Extra branches and excess length}\label{sec:finite}

Use the notation of \eqref{eq:bk}. All algebras are commutative
with identity and the maps preserve the identity.
The image of $A_J\to L_J$ is a finite-dimensional domain over
$F$, hence a field. It contains the generating fields and so is
all of $L_J$. In particular $B_m=L$. The transition maps
$B_k\to B_{k+1}$ are quotients compatible with the maps to $L$.

\paragraph{Which points survive?}
Let $S_i=\Hom_F(L_i,\barF)$ and identify
$S=\Hom_F(L,\barF)$ with its image in $\prod_i S_i$.
Here $\Hom_F$ means unital $F$-algebra maps. For a set of tuples
$S$ write
\[
 S^{[k]}=\{x\in\textstyle\prod_i S_i :
          \pr_J x\in\pr_J S\text{ whenever }1\le |J|\le k\}.
\]
An algebra map from $A$ to $\barF$ is a tuple of embeddings.
It kills $I(J)$ exactly when the tuple on $J$ extends to $L_J$.
Every embedding of $L_J$ extends to $L$. Consequently
\begin{equation}\label{eq:pts}
                 \Hom_F(B_k,\barF)=S^{[k]} .
\end{equation}
In particular $\kp$ is the first $k$ with $S^{[k]}=S$.
The absolute Galois group acts on the embeddings, extending
its action uniquely across purely inseparable extensions.
The action on each of these finite sets factors through a finite
quotient. The subset $S$ is a single orbit.

\begin{proposition}\label{prop:split}
There is a canonical decomposition
\[
 B_k=B_k^\circ\times B_k^{\ext},\qquad
 B_k^\circ/\mm_k=L,
\]
where $B_k^\circ$ is the local Artin factor selected by the
given multiplication map and $\mm_k$ its maximal ideal.
Set $N=[L:F]$ and $\lambda_k=\length_{B_k^\circ} B_k^\circ$.
Then
\begin{equation}\label{eq:budget}
 \dim_F B_k-N=N(\lambda_k-1)+\dim_F B_k^{\ext}.
\end{equation}
The two terms on the right are separately nonincreasing in $k$.
The first is zero exactly when $B_k^\circ\to L$ is an
isomorphism. The second is zero exactly when $S^{[k]}=S$.

More precisely, the local factors correspond to Galois orbits
$O$ in $S^{[k]}$. If a factor has residue field $E_O$ and
module length $\lambda_O$, then
\[
 |O|=[E_O:F]_{\sep},\qquad
 \dim_F B_{k,O}=|O|[E_O:F]_{\ins}\lambda_O.
\]
At every geometric point of this orbit the local length after
base change to $\barF$ is $[E_O:F]_{\ins}\lambda_O$.
\end{proposition}
\begin{proof}
Use the decomposition of an Artinian ring into its localizations
at maximal ideals. The kernel of the quotient to $L$ selects one
factor. Each simple constituent of a local factor is isomorphic
to its residue field, so a composition series gives the dimension
formula. The embeddings of the residue field form one orbit, and
after scalar extension the geometric local lengths are constant
on that orbit by semilinear transport. Their sum is the original
dimension. This proves the formulas and the tests for equality.

A quotient of a local Artin ring is local or zero. Thus each
transition preserves the distinguished factor and maps the
remaining factors onto the remaining factors. The dimensions
of both parts can only decrease.
\end{proof}

For an inseparable $L/F$, the geometric length of $\Spec L$
at a point can itself exceed one. Formula~\eqref{eq:budget}
subtracts that intrinsic contribution before recording excess
thickening. No choice of a section $L\to B_k^\circ$ over $F$
enters the formula.

\begin{example}[Equal points, different lengths]\label{ex:twin}
In characteristic $p$, let $F=\F_p(t)$, $L=F(u)$ with
$u^p=t$, and $L_1=L_2=L$. The two factors represent distinct
coordinate positions. At $k=1$ one gets
\[
 B_1=L\otimes_F L\simeq L[\eps]/(\eps^p),
 \qquad \eps=1\otimes u-u\otimes1 .
\]
All geometric point sets are singletons, but the geometric
lengths of $B_1$ and $L$ are $p^2$ and $p$, respectively.
Here $\lambda_1=p$ and the external factor is zero. Replacing
$L/F$ by a separable quadratic extension instead gives
$B_1\simeq L\times L$, with $\lambda_1=1$ and a nonzero
external factor.
\end{example}

\section{The absolute conormal test}\label{sec:absolute}

Geometric points detect the external factor. To detect
thickening we compute the cotangent space of the distinguished
factor after each successive family of projection tests.

To include generic points, in this section we allow finitely
generated field extensions $L_i/F$ generating $L$ as a field.
In \eqref{eq:bk} the image of $A_J$ may be a proper
subring of $L_J$ with fraction field $L_J$. Localize $B_k$ at the kernel of multiplication
into $L$, obtaining $B_k^\circ$ with maximal ideal $\mm_k$
and residue field $L$. This ring is Noetherian since each
$L_i$ is a localization of a finitely generated $F$-algebra.

\subsection{Keeping the base field as a block}
Let $\kk$ be the prime subfield of $F$. For an intermediate
field $P$ write
\[
 V(P)=\Omega_{P/\kk}\otimes_P L,\qquad V_0=V(F),
 \qquad V_i=V(L_i).
\]
We use the same copy of $V_0$ for every test. Define
\begin{equation}\label{eq:W}
 W_J=\ker\Bigl(V_0\oplus\bigoplus_{i\in J} V_i
                  \longrightarrow V(L_J)\Bigr),
 \qquad W=W_{[m]} ,
\end{equation}
where the map sums the maps on differentials. Extend vectors
by zero on missing coordinates, so that $W_J\subseteq W$.
In particular $W_{\{i\}}$ consists of $(v,-d_i v)$ where $d_i$
is the natural map $V_0\to V_i$.

\begin{theorem}\label{th:absolute}
Over any field $F$ there is a natural isomorphism
\begin{equation}\label{eq:conormal}
 \mm_k/\mm_k^2\ \simeq\
             W\Big/\sum_{1\le |J|\le k} W_J .
\end{equation}
The quotient is finite dimensional even if the individual
spaces in \eqref{eq:W} are infinite dimensional. Write $a_k$
for its dimension. For $L/F$ finite,
\begin{equation}\label{eq:joint}
       B_k=L\quad\Longleftrightarrow\quad
          S^{[k]}=S\ \text{ and }\ a_k=0,\qquad
       \lambda_k\ge 1+a_k .
\end{equation}
Here $B_k=L$ always refers to the given map.
\end{theorem}
\begin{proof}
First consider a local $\kk$-algebra $R$ with maximal ideal
$I$ and residue field $P$. Every field extension of the prime
field is formally smooth \cite[Tag 0321]{Stacks}.
Hence $R/I^2\to P$ has a $\kk$-algebra section $s$. The map
\[
          r\longmapsto (r\bmod I^2)-s(r\bmod I)
\]
is a $\kk$-derivation into $I/I^2$, since the kernel is
square-zero. Its restriction to $I$ induces the identity.
It follows that the canonical conormal sequence
\begin{equation}\label{eq:local}
 0\to I/I^2\longrightarrow\Omega_{R/\kk}\otimes_R P
       \longrightarrow\Omega_{P/\kk}\to0
\end{equation}
is exact. The injection is canonical even though the section
used to prove injectivity need not be.

For each $J$ form the tensor product
\[
 R_J^0= F\otimes_{\kk}
                 \Bigl(\bigotimes_{i\in J} L_i\Bigr),
 \qquad P_J=\ker(R_J^0\longrightarrow L_J),
\]
where all tensor products here are over $\kk$. Localizing at
$P_J$ gives residue field $L_J$. The differential module of a
tensor product is the direct sum of the extended differential
modules of its factors. Thus \eqref{eq:local} identifies the
conormal space at $P_J$, extended to $L$, with $W_J$.
Naturality identifies its image in the conormal space at
$P_{[m]}$ with extension by zero on the omitted blocks.

The singleton ideals identify each copy of $F$ in an $L_i$
with the initial copy of $F$. Dividing $R_{[m]}^0$ by their
extensions therefore gives exactly $A$. The image of each
$P_J$ then generates $I(J)A$. Hence imposing all the tested
ideals and localizing at $P_{[m]}$ gives $B_k^\circ$. Passing
to the maximal ideal modulo its square divides $W$ by precisely
the indicated sum. This proves \eqref{eq:conormal} and finiteness
follows from Noetherianity of $B_k^\circ$.

Nakayama's lemma gives $a_k=0$ exactly when $\mm_k=0$.
For a finite extension apply Proposition~\ref{prop:split}.
The residue field and $\mm_k/\mm_k^2$ contribute $1$ and
$a_k$ to the length.
\end{proof}

\subsection{What relative differentials miss}

The size of the first quotient has a finite description. For
$L/F$ finite put
\[
 D_i=\ker(V_0\to V_i),\quad D=\ker(V_0\to V(L)),
 \quad H_i=\Omega_{L_i/F}\otimes_{L_i} L,\quad H=\Omega_{L/F}.
\]

\begin{proposition}\label{prop:relative}
There is a natural exact sequence
\begin{equation}\label{eq:relative}
 0\longrightarrow D/\textstyle\sum_i D_i
 \longrightarrow\mm_1/\mm_1^2
 \longrightarrow\ker\bigl(\textstyle\bigoplus_i H_i\to H\bigr)
 \longrightarrow0 .
\end{equation}
In particular $a_1=\sum_i\dim_L H_i-\dim_L\sum_i D_i$.
\end{proposition}
\begin{proof}
Let $P=(V_0\oplus\bigoplus_i V_i)/\sum_i W_{\{i\}}$.
Using the graphs describing the singleton relations gives
an exact row
\[
 0\longrightarrow V_0/\textstyle\sum_iD_i
   \longrightarrow P\longrightarrow\textstyle\bigoplus_i H_i
   \longrightarrow0 .
\]
Map this row to $0\to V_0/D\to V(L)\to H\to0$. The map on
the left is onto. The kernel sequence and \eqref{eq:conormal}
give \eqref{eq:relative}.

For any finite extension $P'/F$ present $P'$ as
$F[x_1,\ldots,x_n]/\mathfrak p$ and localize at the maximal
ideal $\mathfrak p$. The polynomial local ring is regular of
dimension $n$, so \eqref{eq:local} gives a conormal subspace
of dimension $n$ in
$(\Omega_{F/\kk}\otimes_F P')\oplus(P')^n$.
Projection of the conormal subspace onto the second summand
has cokernel $\Omega_{P'/F}$. Its kernel is the
kernel of the map from base differentials to $\Omega_{P'/\kk}$.
These two spaces thus have equal finite dimension. In particular
$\dim D=\dim H$, and $\dim D_i=\dim H_i$ after scalar extension.
Since $\bigoplus_i H_i\to H$ is onto, taking dimensions proves
the claim.
\end{proof}

\Needspace{16\baselineskip}
\begin{example}\label{ex:blind}
Take $F=\F_p(s,t)$ with independent variables and put
\[
 \alpha^{p^2}=s,\qquad u^p=t,\qquad \beta=\alpha+u,
 \qquad L_1=F(\alpha),\quad L_2=F(\beta),\quad L=F(\alpha,u).
\]
The coordinate degrees are both $p^2$ and $[L:F]=p^3$.
Indeed $\beta^{p^2}=s+t^p$ is not a $p$th power in $F$,
and the roots of the independent variables give a monomial
basis of $L$. All geometric point sets are singletons. Also
$d\alpha,d\beta=d\alpha+du$ form a basis of $\Omega_{L/F}$,
so the relative kernel in \eqref{eq:relative} is zero.
But $D_1=D_2=L\,ds$ and $D=L\,ds+L\,dt$. In fact
\[
 B_1=L_1[T]/\bigl((T^p-\alpha^p-t)^p\bigr).
\]
The inner polynomial is irreducible over $L_1$ because
$[L:L_1]=p$. Hence $a_1=1$ and $\lambda_1=p$.
Both geometric points and the uncorrected relative kernel
miss this thickening.
\end{example}

\section{How many blocks suffice?}\label{sec:arity}

We return to a finite extension $L/F$. A set $D$ of blocks is
called an anchor here if $L/L_D$ is separable. An anchor
may be empty. The differential test for such a set is particularly
simple.

\subsection{From a separating set to a bound}

\begin{lemma}\label{lem:anchor}
The least anchor size $\tau$ equals the least number of the spaces
$H_i$ whose images span $H$. In particular $\tau\le h$.
If $D$ is an anchor and $k\ge |D|+1$, then $B_k$ is reduced.
\end{lemma}
\begin{proof}
The span of the images for $i\in D$ equals the image of
$\Omega_{L_D/F}\otimes_{L_D} L$, by the product and quotient
rules. Its cokernel is $\Omega_{L/L_D}$, which vanishes
precisely for a finite separable extension
\cite[Section 10.158]{Stacks}. The full collection spans $H$,
so at most $h$ successive strict increases suffice.

Set $E=L_D$. Impose just the equations on $D$ and on every
$D\cup\{i\}$ with $i\notin D$. For $D=\varnothing$ omit the
empty test. The resulting quotient of $A$ is
\begin{equation}\label{eq:star}
                   \bigotimes_{i\notin D} L_{D\cup\{i\}} \quad\text{over } E .
\end{equation}
Indeed the first equations replace $A_D$ by $E$, and each
remaining set of equations replaces $E\otimes_F L_i$ by the
indicated compositum over $E$. No other factors are identified.
Every tensor factor in \eqref{eq:star} is finite separable over
$E$, so the tensor product is a finite product of fields.
The further quotient $B_k$ is reduced. This argument permits
$E/F$ to be inseparable.
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem A]
Scheme equality implies equality of geometric points. At
$k\ge\max(\kp,\tau+1)$ the algebra $B_k$ is reduced by
Lemma~\ref{lem:anchor} and has just the distinguished local factor
by Proposition~\ref{prop:split}. It is therefore $L$.
The full test always suffices, including when $\tau=m$.
\end{proof}

There is a useful companion bound involving only the separable
degree $N_s=[L:F]_{\sep}$. Write $\nu(n)$ for the number of
prime factors counted with multiplicity, with $\nu(1)=0$.
Then
\begin{equation}\label{eq:ptarity}
                   \kp\le\min\{m,1+\nu(N_s)\}.
\end{equation}
Starting from the empty set, add one block at a time that strictly
increases the number of distinct projected tuples of $S$, until
projection is injective. Such a block exists whenever two tuples
still agree on the chosen set. Projection between the corresponding
transitive Galois sets has equal fiber sizes. The strict integer
ratios multiply to $N_s$, so there are at most $\nu(N_s)$ additions.
Once the chosen blocks identify a tuple, testing them together
with each remaining block forces that tuple everywhere.

Grouping matters even when $\kp=1$. For $h\ge2$ take
$F=\F_p(t_1,\ldots,t_h)$ and $L=F(t_1^{1/p},\ldots,t_h^{1/p})$.
Use $L$ as one block and the $h$ simple root fields as the others.
Then $\dim_L\Omega_{L/F}=h$, but $\tau=1$ and $\ks=2$.
Indeed the singleton tensor product has dimension $p^{2h}$
over $F$, while Theorem A gives the upper bound two.

\Needspace{15\baselineskip}
\subsection{Sharp examples in every positive characteristic}

\begin{proposition}\label{prop:mixed}
Let $s,e\ge1$, $n=p^e$, and let $q\ne p$ be a prime.
There is a diagram of $s+1$ fields in characteristic $p$ for
which
\[
 [L:F]=(qn)^s,\quad h=\tau=s,\quad \kp=\ks=s+1.
\]
At every $1\le k\le s$ its distinguished factor has length $n$
and the external factor has $F$-dimension
$(q^{s+1}-q^s)n^{s+1}$.
\end{proposition}
\begin{proof}
Choose an algebraically closed field $K$ of characteristic $p$
and independent variables $t_i,u_i$ for $1\le i\le s$. Over
$F=K(t_1,\ldots,t_s,u_1,\ldots,u_s)$ take
\[
 z_i^q=t_i,\quad w_i^n=u_i,\quad
 L=F(z_1,\ldots,z_s,w_1,\ldots,w_s).
\]
Use $L_i=F(z_i,w_i)$ for $i\le s$ and
$L_{s+1}=F(\prod_i z_i,\sum_i w_i)$.
The independent variables give the degrees by reducing monomial
exponents modulo $q$ and $n$. For the last coordinate,
$\prod_i t_i$ has valuation one at $t_1$, and $\sum_i u_i$ is
not a $p$th power, as its derivative in $u_1$ is one. Its
separable and purely inseparable parts are linearly disjoint.
Thus every coordinate has degree $qn$.

Any $s$ coordinates recover the omitted one by multiplication
and addition or by division and subtraction. Their tensor map to
$L$ is an isomorphism by dimension. Smaller tensor maps are
injective by extension to an $s$-set. Therefore $B_k=A$ for
$k\le s$. Over $\barF$ it has $q^{s+1}$ points, each of length
$n^{s+1}$. The target has $q^s$ points, each of length $n^s$.
The length statements follow from Proposition~\ref{prop:split}.
The $dw_i$ form a basis of $\Omega_{L/F}$ and each coordinate
contributes just one line, giving $h=\tau=s$.
\end{proof}

Omitting all $w_i$ gives a separable example with $h=0$ and
$\kp=\ks=s+1$. Omitting all $z_i$ gives $\kp=1$ and
$\ks=h+1=s+1$, with local length $\lambda_k=p^e$
and excess length $p^e-1$ for every $k\le s$.
The same degree arguments prove both claims and complete
the proof of Theorem A.

These two cases distinguish three questions. In the separable
case $a_k=0$ even when extra points remain. In the purely
inseparable case the last generator satisfies the single equation
$(T-\sum_i w_i)^n=0$ over $L$, so $a_k=1$ for every $k\le s$
while $n$ is unbounded. Thus $a_k$ detects whether the specified
factor is a field. Counting points tests for other factors,
and computing length measures the extent of thickening.

\section{Point counts and absolute tangent lifts}\label{sec:count}

Here the finite extension of Section~\ref{sec:finite} arises
over a function field. Let $Y_0$ be a geometrically integral variety
of finite type over $\F_q$ and dimension $d$. Put
$F=\F_q(Y_0)$ and let $L/F$ be finite. We give an arithmetic test on one dense open of
$Y_0$. All products of coordinate models in this section are
over that open. The base is present in every test and does not
count toward the arity.

\subsection{Models on a common open}
On a nonempty affine open $U=\Spec R\subseteq Y_0$, choose
finitely many field generators in each $L_i$ and invert a common
denominator so they are integral over $R$. Let $R_i$ be the
subalgebras they generate, $R_J$ the subalgebra generated by
the $R_i$ for $i\in J$, and $\mathcal X=\Spec R_{[m]}$.
These algebras are finite over $R$ and have generic fibers $L_J$.
Use the multiplication kernels of the models in \eqref{eq:bk}
to form finite schemes $\mathcal Z_k$ over $U$ containing
$\mathcal X$. Localization is exact, so the generic fibers are
$\Spec B_k$. In particular point counts below use the actual
closed images, which need not be the images of the rational
points of $\mathcal X$.

For $Q=q^f$ write
\[
 P_k(f)=|\mathcal Z_k(\F_Q)\setminus\mathcal X(\F_Q)|.
\]
Let $T_k(f)$ count $\F_q$-morphisms from
$\Spec\F_Q[\eps]/(\eps^2)$ to $\mathcal Z_k$ whose center lies
in $\mathcal X(\F_Q)$. Define $T_X(f)$ similarly with target
$\mathcal X$. These are \emph{absolute} tangent lifts.
Their base point in $U$ is allowed to move to first order.

\Needspace{20\baselineskip}
\begin{theorem}\label{th:counts}
After shrinking $U$ once, for every $k$ and $f\ge1$,
\begin{equation}\label{eq:counts}
 T_k(f)=|\mathcal X(\F_Q)|Q^{d+a_k},\qquad
 T_X(f)=|\mathcal X(\F_Q)|Q^d.
\end{equation}
For each orbit $O$ in \eqref{eq:pts} let $c_O$ be the degree over
$\F_q$ of the algebraic closure of $\F_q$ in $E_O$. Then
\begin{equation}\label{eq:LW}
 Q^{-d}P_k(f)=
        \sum_{\substack{O\ne S\\c_O\mid f}} c_O+O(Q^{-1/2})
                     \qquad(f\to\infty).
\end{equation}
The error is zero when $d=0$.
For all sufficiently large multiples $f$ of one positive integer
common to the diagram,
\[
 B_k=L\quad\Longleftrightarrow\quad
              P_k(f)=0\ \text{ and }\ T_k(f)=T_X(f).
\]
\end{theorem}
\begin{proof}
The finitely many generic idempotents and the identities among
them extend after clearing denominators. For each resulting
factor, take the closure of its generic reduced point. This is
a finite integral model with function field $E_O$. The kernel
of the quotient to this model is generically nilpotent. A fixed
power vanishes after shrinking, since all the modules are finite
over $R$. Thus these integral models give precisely the reduced
supports. For the distinguished factor the model is $\mathcal X$.
We can make them smooth over $\F_q$ by removing the images of
their nonsmooth loci under the finite maps to $U$. Those images
are proper closed subsets since the generic field extensions
of $\F_q$ are separably generated.

At the generic point of $\mathcal X$ the absolute conormal
sequence \eqref{eq:local}, now over $\F_q$, shows that the rank
of $\Omega_{\mathcal Z_k/\F_q}|_{\mathcal X}$ is $d+a_k$.
The differentials over $\F_q$ and over its prime field agree.
By generic freeness and another simultaneous shrinking these
ranks are constant along $\mathcal X$. At a rational center
the lifts form the tangent space over $\F_Q$, proving
\eqref{eq:counts}.

For the integral model of $E_O$ one can make the constant
field $\F_{q^{c_O}}$ act on its coordinate ring after shrinking,
again by clearing denominators. Over this field the model is
geometrically integral, since the constants are algebraically
closed in its function field and the constant field is perfect.
There are no $\F_Q$-points unless $c_O\mid f$. Otherwise the
$c_O$ embeddings of the constants give $c_O$ conjugate varieties,
each contributing $Q^d+O(Q^{d-1/2})$ by Lang--Weil
\cite{LangWeil}. For dimension zero one simply counts embeddings.
Summing over the external factors proves \eqref{eq:LW}.

Take $f$ divisible by all $c_O$, including that of $L$.
Then $\mathcal X(\F_Q)$ is nonempty for large $f$, and any
external orbit contributes points. If there is no such orbit
the external factor is empty on the chosen open, so $P_k(f)$
vanishes identically. Now apply \eqref{eq:joint}.
\end{proof}

\subsection{Which extension degrees suffice?}

\begin{corollary}[Optimal uniform period]\label{cor:period}
Fix an integer $M\ge1$. For every diagram with
$[L_i:F]_{\sep}\le M$ for all $i$, the final equivalence of
Theorem~\ref{th:counts} holds for all sufficiently large multiples
of
\[
                         P(M)=\operatorname{lcm}(1,\ldots,M).
\]
Every positive integer with this uniform property is divisible
by $P(M)$. The threshold for the multiples may depend on
the diagram.
\end{corollary}
\begin{proof}
Since $Y_0$ is geometrically integral, $F$ and
$\overline{\F}_q$ are linearly disjoint over $\F_q$.
The $q$-power automorphism on the constants therefore extends
to an automorphism $\sigma$ of $\barF$ over $F$.
Each cycle of $\sigma$ on each $S_i$ has length at most $M$.
Hence $\sigma^{P(M)}$ fixes every tuple of embeddings.
Such a tuple in \eqref{eq:pts} specifies an embedding of its
residue field $E_O$ into $\barF$. The image is generated over
$F$ by the coordinate images, so it is fixed pointwise by
$\sigma^{P(M)}$. In particular $c_O\mid P(M)$ for every $O$,
including $S$. Apply the proof of Theorem~\ref{th:counts}.

Conversely, for any $2\le n\le M$ take
$Y_0=\Spec\F_q$ and $L_1=L_2=L=\F_{q^n}$.
At $k=1$ we have $\dim_F B_1=n^2>n$.
Whenever $n\nmid f$ neither scheme has any $\F_Q$-points
and both lift counts vanish. Any period not divisible by $n$
would have arbitrarily large multiples of this kind, contradicting
the required equivalence. This proves optimality.
\end{proof}

\section{From the generic point to all top-dimensional branches}
\label{sec:global}

Return to \eqref{eq:Z} with $d=\dim X$. Unless specified
otherwise $K$ is arbitrary. Put $L=K(X)$ and $L_J=K(Y_J)$
inside $L$, with $L_\varnothing=K$. On affine charts at the
generic point the functions from the factors generate the
coordinate ring of the image. Thus $L_J$ is the compositum of
the corresponding singleton fields, and $L_{[m]}=L$.

\subsection{The generic conormal space}

Write $\eta$ for the generic point of $X$, $\mathcal I$ for its
ideal sheaf in $Y$ and $\mathcal I_k$ for that of $Z_k$.
Apply \eqref{eq:W} with $F=K$. Define $b$ as the least
number of blocks in a set $B$ for which $L/L_B$ is finite
separable, and put $h_X=\dim_L\Omega_{L/K}$.

\begin{proposition}\label{prop:generic}
For every field $K$ there is a natural isomorphism
\[
 \bigl(\mathcal I/(\mathcal I^2+\mathcal I_k)\bigr)_\eta
     \simeq W\Big/\sum_{1\le |J|\le k}W_J .
\]
It vanishes exactly when $k\ge\kg$. Moreover,
\begin{equation}\label{eq:generic}
 \kg\le\min(m,b+1),\qquad b\le h_X .
\end{equation}
If $K$ is perfect, then $h_X=d$ and the bound
$\kg\le\min(m,d+1)$ is sharp.
\end{proposition}
\begin{proof}
Choose affine charts in the singleton factors meeting the
projections of $\eta$. All nonzero elements of their coordinate
rings have nonzero image in $L$. Inverting those elements first
replaces the ambient ring by $\bigotimes_{i=1}^m L_i$ over $K$.
The localized ideal for a projected image is the kernel of
multiplication into $L_J$, since localization preserves kernels.
Localizing further at the prime of $\eta$ now gives precisely
the local description of Theorem~\ref{th:absolute}. The left
side is the maximal ideal modulo its square in
$\cO_{Z_k,\eta}$. Nakayama and coherence give the equivalence
with equality on a neighborhood.

As in Lemma~\ref{lem:anchor}, choose at most $h_X$ blocks
spanning the relative differential space. The extension over their
compositum is finitely generated with zero relative differentials,
hence finite separable. For a minimal such $B$ with $b<m$, impose
the $B$ and $B\cup\{i\}$ tests at $\eta$. After inverting all
nonzero functions on $Y_B$, the projected image $Y_{B\cup\{i\}}$
has generic fiber $\Spec L_{B\cup\{i\}}$ over $Y_B$. Indeed
this fiber is integral, of finite type and dimension zero.
The resulting product is finite étale over $L_B$.
The local ring of any further closed subscheme at $\eta$ is
then a field, necessarily $L$. For $B=\varnothing$ the base
is $\Spec K$ and the singleton fields are already finite
separable. For $b=m$ use the full test.

When $K$ is perfect the differential dimension equals the
transcendence degree. To see sharpness put $s=\min(m,d+1)$.
For $s\ge2$ take $x_1+\cdots+x_s=0$ in $\A^s$. Add $d-s+1$
free coordinates to the first block and use points for the
remaining $m-s$ blocks. Tests on fewer than $s$ blocks impose
no equation, and the test on the first $s$ gives $X$. For $s=1$
the bound is automatic and is attained by a product.
\end{proof}

For perfect $K$ one may repeat the proof of
Theorem~\ref{th:absolute} using $K$ in place of the prime field,
since each residue field $L_J$ is formally smooth over $K$.
In this relative calculation the base summand
$\Omega_{K/K}\otimes_K L$ vanishes. Write $N_J$ and $N$ for
the resulting kernels. If all $L/L_J$ are separably generated,
then $\Omega_{L_J/K}\otimes_{L_J}L\to\Omega_{L/K}$ is injective.
Now $N_J$ consists exactly of the vectors of $N$ supported on
$J$. Thus $\kg$ is the least $k\ge1$ for which $N$ is spanned
by vectors supported on at most $k$ blocks each.
Separability matters. For the curve $x=y^p$ over a perfect
field of characteristic $p$, the relative kernel $N$ is generated by
$dx$ alone, but both singleton images are full lines and
$\kg=2$.

\subsection{Dimension and the common base}

For an integral closed subscheme $C$ of $Y$ let $r_C(J)$ be
the dimension of its closed image in the coordinates $J$, with
$r_C(\varnothing)=0$. This rank counts the transcendence degree
of the fields generated by the coordinate functions on $C$.
We use the actual images of $C$ even when $C$ does not dominate
the individual factors.

\begin{lemma}\label{lem:rank}
If $C$ is a reduced irreducible component of $Z_k$ and
$d=kq+s$ with $0\le s<k$, then
\[
                     \dim C\le mq+s .
\]
This bound is attained over every field. If $k>d$ and
$\dim C=d$, then $r_C(J)=r_X(J)$ for every $J\subseteq[m]$.
\end{lemma}
\begin{proof}
The function $r_C$ is increasing and submodular. Indeed, choose
finite lists of affine coordinate generators at the generic
image points. Their transcendence degrees are ranks in the
algebraic matroid of the resulting functions. Grouping the
generators into blocks preserves submodularity.
Choose blocks greedily by largest rank increment. The increments
$u_1,\ldots,u_m$ are nonnegative, integral and nonincreasing.
Since the first $k$ blocks project into a tested image,
$\sum_{j\le k}u_j\le d$. Hence $u_k\le q$ and
$\dim C\le d+(m-k)q=mq+s$.

For sharpness with $d>0$, use $n=mq+s$ scalar coordinates
grouped into $s$ blocks of size $q+1$ and $m-s$ blocks of
size $q$. A zero-size block is a point. In $d$ variables
take the closure of the monomial image with exponent columns
\[
               (1,j,j^2,\ldots,j^{d-1})^{\mathsf t},
                        \qquad 1\le j\le n .
\]
Every set of at most $d$ columns is independent over $\mathbb Q$
by the Vandermonde determinant. Thus distinct monomials in
the corresponding outputs map to distinct monomials, in every
characteristic. This gives an integral image of dimension $d$
whose tested projections are dense in their full products.
Its closure $Z_k$ is $\A^n$. For $d=0$ take a point.

Suppose now that $k>d$ and $\dim C=d$. Fix any $J$.
Choose $A\subseteq J$ by adjoining blocks of positive rank
increment for $C$ until $r_C(A)=r_C(J)$. This is possible by
submodularity. Continue with arbitrary blocks of positive
increment until reaching a set $D\supseteq A$ of rank $d$.
Every step increased rank by at least one, so $|D|\le d$.
For each $i$, the image of $C$ on $D\cup\{i\}$ has dimension
$d$ and lies in the integral tested image $Y_{D\cup\{i\}}$ of
dimension at most $d$. It is therefore dense there. Projecting
again gives
\[
 r_X(A)=r_C(A),\qquad r_X(A\cup\{i\})=r_C(A\cup\{i\})=r_C(A)
                          \quad (i\in J).
\]
By submodularity for $X$ none of the remaining blocks in $J$
can raise this rank, giving $r_X(J)=r_C(J)$.
\end{proof}

\begin{proof}[Proof of Theorem B]
For $k>d$ the bound reads $\dim Z_k\le d$, and $X\subseteq Z_k$
gives equality. Lemma~\ref{lem:rank} proves the rank assertion.
For tested $J$, inclusion in $Y_J$ and equality of dimensions
give equality of the closed images by integrality.

For arbitrary $K$, choose $B$ of rank $d$ by successive
positive rank increments for $X$, so $|B|\le d$.
If $K$ is perfect, choose instead a set $B$ of size $b$ from
Proposition~\ref{prop:generic}. It also has rank $d$ and
$b\le d$. For $d=0$ take $B=\varnothing$.
Every top-dimensional component of every $Z_k$ with $k>d$
dominates $Y_B$ by rank equality.

The morphisms $X\to Y_B$ and $Y_{B\cup\{i\}}\to Y_B$ for
$i\notin B$ are dominant and generically finite. They become
finite over a common dense open $U$. Indeed, for each source
one can first take an affine neighborhood of its generic point
over an affine open of $Y_B$. Clear the denominators of monic
equations for the algebra generators there and remove the
closure of the image of the omitted locus, which has dimension
less than $d$.
For every $k>d$, the tests on $B$ and $B\cup\{i\}$ place
$Z_k$ over $U$ as a closed subscheme of the fiber product of
these projected images over $U$. With $B=\varnothing$ only
the singleton tests are needed for this inclusion.
Hence all these schemes are finite over $U$. Generic freeness
allows us to make them flat by shrinking $U$ once more.

If $L/L_B$ is separable, the projected images can also be made
étale over $U$, since their generic fibers are finite separable
and the maps are now finite. The closed subschemes $X$ and
$Z_k$ of the resulting finite étale product are unramified
over $U$ and already flat, hence finite étale. A closed
immersion between finite étale schemes over the same base is
open and closed, as one sees after étale-local trivialization.
This proves the perfect-field assertion, including the bound
from \eqref{eq:generic}. For arbitrary $K$ the same étale
argument works with $|B|=b$ for $k>\max(d,b)$.
\end{proof}

\begin{remark}\label{rem:orbits}
In the finite étale case, the common base gives a finite
description of all top-dimensional branches. Put $F=L_B$. In the product of the sets
of $F$-embeddings of $L_{B\cup\{i\}}$ into $\barF$ for
$i\notin B$, retain just the tuples whose coordinate points,
with the base fixed, belong to every tested $Y_J$.
The Galois orbits of this subset are the top-dimensional
components. Indeed the generic fiber is finite étale, its
closed points correspond to these orbits, and their closures
are exactly the components dominating the base. It is essential
to retain also the tests $J$ that omit some base blocks.
For instance, on $(t,z,w)=(u^2,u,u)$ over $\mathbb Q$ take
$t$ as base. The pairs involving $t$ allow $w=\pm z$
generically. The remaining pair forces $w=z$.
\end{remark}

\subsection{Three limits of the generic description}

\begin{example}[Failure over an imperfect field]\label{ex:imperfect}
Let $K=\F_p(s,t)$, $a^p=s$, $b^p=t$ and $L=K(a,b)$.
Embed $X=\Spec L[u]$ by the inclusions of the three coordinate
rings $K(a)[u]$, $K(b)$ and $K(a+b)$. Any two of $a,b,a+b$
generate $L$ of degree $p^2$ over $K$. Thus each pair gives
an injective tensor map, but
\[
 Z_2=\Spec L[u,\eps]/(\eps^p),\qquad \kg=3 .
\]
Here $\eps$ is the third coordinate generator minus the sum of the first two.
The extra nilpotent persists at the generic point although
$2>\dim X$.
\end{example}

\begin{example}[Generic equality with extra components]\label{ex:covers}
Take $m\ge3$ and a prime $\ell$. Over the complex line with
distinct points $a_1,\ldots,a_{m-1}$ removed, consider the
$m$ finite étale covers
\[
 z_i^\ell=t-a_i\quad(i<m),\qquad
 z_m^\ell=\prod_{i<m}(t-a_i).
\]
In their product over $\mathbb C$ impose a common $t$ and
$z_m=\prod_{i<m}z_i$ to define $X$. This is the fiber product
of the first $m-1$ covers over the punctured line. Its generic
fiber is a field of degree $\ell^{m-1}$. Indeed, at each new
$a_i$ the preceding covers extend as finite étale covers
near that point, since their right sides are units there. In any extended
valuation $t-a_i$ still has value one, so the new equation is
Eisenstein. This proves the degree assertion by induction.
The product is finite flat over the line with those points
removed, so the generic integrality gives integrality of $X$.

Every nonempty proper projection has image the full fiber product over
the common base. If $z_m$ is retained, choose all but one of
the omitted roots and solve for the last by division. This
works on geometric points and the target is reduced. Therefore
for $2\le k<m$ the only constraints are the equalities of the
base coordinates. The ratio $z_m/\prod_{i<m}z_i$ splits $Z_k$
into $\ell$ disjoint copies of $X$, indexed by the $\ell$th
roots of unity. Thus $\kg=2$ while even geometric point
reconstruction needs all $m$ blocks.
\end{example}

\begin{example}[An isolated point missed by the common open]\label{ex:isolated}
For each $k\ge2$, take the curve over $\mathbb Q$ parametrized by
\[
             x_j(t)=\prod_{\substack{0\le h\le k\\h\ne j}}(t-h),
                            \qquad 0\le j\le k .
\]
After omitting $x_i$, the remaining polynomials form a basis
of the polynomials of degree at most $k$ vanishing at $i$,
as evaluation at the other $k$ integers shows. In particular
they span $t-i$. Each such projection is a closed embedding
of the affine line, and so is the full parametrization.
The origin is outside $X$ since some $x_j$ is always nonzero.
It belongs to $Z_k$, since the
projection omitting $i$ takes $t=i$ to the origin.

A tangent vector $v$ to $Z_k$ there must, for every $i$,
satisfy $v_j=c_i/(i-j)$ for $j\ne i$ with some scalar $c_i$,
by differentiating at $i$. For $i=0,1,2$ this gives respectively
$v_1=2v_2$, $v_0=-v_2$ and $v_1=2v_0$. Hence these entries
vanish, and $i=0$ gives all remaining entries zero.
Nakayama's lemma makes the origin an isolated reduced point.
Thus even smooth maximal tested images permit a component of
smaller dimension. Adding $d-1$ free variables to one block
gives a component of dimension $d-1$ for any $1\le d<k$.
\end{example}

\Needspace{25\baselineskip}
\subsection{Where can a discrepancy remain?}
Distinct components may intersect away from the common open.
The decomposition of Proposition~\ref{prop:split} has a useful
substitute in this setting.

\begin{proposition}\label{prop:support}
Let $X\subseteq Z$ be a closed immersion of finite type schemes
over $K$, with $X$ integral and generic point $\eta$.
Write $\mathcal M$ for the ideal of $X$ and set
\[
 \mathcal T=\bigcup_{n\ge1}(0:_{\mathcal M}\mathcal M^n),
 \qquad
 \mathcal B=\ker(\mathcal T\to i_{\eta *}\mathcal T_\eta),
\]
where the second map takes germs, using the sheaf with value
$\mathcal T_\eta$ on opens containing $\eta$ and zero elsewhere.
Then $0\subseteq\mathcal B\subseteq\mathcal T\subseteq\mathcal M$
is a coherent filtration with the following properties.
\begin{enumerate}
\item $\mathcal B$ is supported on a proper closed subset of $X$.
\item $\mathcal T/\mathcal B$ is supported on $X$ and has no
nonzero coherent subsheaf supported on a proper closed subset
of $X$. If $X$ is a component of $Z$ and $\cO_{Z,\eta}$ has
length $\lambda$, then $(\mathcal T/\mathcal B)_\eta$ has
length $\lambda-1$.
\item $\Supp(\mathcal M/\mathcal T)=
          \overline{|Z|\setminus |X|}$.
\end{enumerate}
\end{proposition}
\begin{proof}
The union stabilizes by Noetherianity. The second kernel is
coherent, since on affine opens meeting $X$ it is the kernel
of localization of a finite module at the prime of $\eta$.
It vanishes at $\eta$, and the quotient embeds into the sheaf
of germs, proving the first two support claims. At the generic
point of a component, $\mathcal M_\eta$ is the nilpotent
maximal ideal of the Artin local ring, giving the stated length.
Off $X$ one has $\mathcal T=0$ and $\mathcal M=\cO_Z$, so
closedness of support gives one inclusion in the last claim.
On an open contained set-theoretically in $X$ the ideal is
locally nilpotent, giving the other inclusion.
\end{proof}

For $Z=Z_k$ under the perfect-field hypotheses of Theorem B,
$\mathcal T/\mathcal B=0$ since $X$ has generic length one.
The following cases illustrate why both the location and
the type of the error matter. Each row lists all nonzero
quotients in the indicated example.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Case & Nonzero quotient & Source of the discrepancy\\
\midrule
Example~\ref{ex:imperfect}, $k=2$ & $\mathcal T/\mathcal B$
    & Generic thickening\\
Example~\ref{ex:covers}, $2\le k<m$ & $\mathcal M/\mathcal T$
    & Extra curves\\
Theorem C & $\mathcal B$ & Thickening at the origin\\
\bottomrule
\end{tabular}
\end{center}
Indeed the ideal in Example~\ref{ex:imperfect} is nilpotent
and free over $L[u]$, so its map to the generic stalk is injective.
In Example~\ref{ex:covers} the other components are disjoint
from $X$. The last row follows from the construction below.

\section{Prescribing the first separating jet}\label{sec:jets}

Fix $k\ge2$ and $D\ge k$. In $k+1$ coordinates the order-$k$
tests include all proper projections. We arrange exactly one
relation of degree at most $D$ whose two monomials together
use every variable. We also need to exclude relations between
low and high degrees, since those could be visible in small
truncated rings.

\subsection{Choosing the exponents}

Write $a_i=M+\delta_i$ for $0\le i\le k$. For $k=2$ take
\[
 M=D^2+1,\qquad (\delta_0,\delta_1,\delta_2)=(0,1,D).
\]
For $k\ge3$ put $b_0=(D+1)^2$ and take
\begin{align*}
 \delta_0&=0,\qquad \delta_1=1,\qquad
 \delta_i=b_0^{\,i-1}\quad(2\le i<k),\\
 \delta_k&=D-\sum_{i=2}^{k-1}\delta_i,\qquad
 R=\max_i|\delta_i|,\qquad M=(2D+1)R+1 .
\end{align*}
All $a_i$ are positive. For a monomial $x^u$ its weight is
$\sum_i a_i u_i$. Let
\[
 I=\ker\bigl(K[x_0,\ldots,x_k]\longrightarrow K[t],
                       \quad x_i\longmapsto t^{a_i}\bigr),
 \qquad \mathfrak n=(x_0,\ldots,x_k).
\]
This prime ideal defines our integral curve $X$, since
$t=x_1/x_0$ in its function field. Let $J$ be the ideal of $Z_k$.
It is generated by the contractions of $I$ to all proper
coordinate subrings, by the definition of the closed images.

\Needspace{20\baselineskip}
\begin{lemma}\label{lem:collision}
For $f=x_1^D-x_0^{D-k+1}x_2\cdots x_k$ one has
\begin{equation}\label{eq:collision}
 J\subseteq\mathfrak n^{D+1},\qquad
 I+\mathfrak n^{D+1}=(f)+\mathfrak n^{D+1}.
\end{equation}
\end{lemma}
\begin{proof}
For $0\le j\le D$ every weight in degree $j$ is strictly
smaller than every weight in higher degrees. Indeed for $k=2$
we have $j(M+D)<(j+1)M$. For $k\ge3$ we have
$j(M+R)<(j+1)(M-R)$.

Suppose two distinct monomials of equal weight have degree
at most $D$. Their degrees agree. Write $c_i$ for the
differences of the exponents, so that $\sum_i c_i=0$ and
$|c_i|\le D$. For $k\ge3$ equality of weights gives
\[
 0=c_1+D c_k+\sum_{i=2}^{k-1}(c_i-c_k)b_0^{\,i-1}.
\]
The constant has absolute value at most $D+D^2<b_0$, and
each other coefficient has absolute value at most $2D<b_0$.
Successive reduction modulo $b_0$ and division by $b_0$ give
\[
 c_1=-D c_k,\qquad c_i=c_k\ (2\le i\le k),\qquad
 c_0=(D-k+1)c_k .
\]
For $k=2$ these identities follow directly from $c_1+Dc_2=0$.
Thus $c_k=\pm1$. Since one monomial already uses $D$ copies
of $x_1$, the pair consists exactly of the two terms of $f$.
Conversely those terms have the same weight.

In a polynomial in $I$ the coefficients sum to zero in each
weight separately. Consequently the part of degree at most $D$
is a scalar multiple of $f$. Both terms cannot occur together
in a proper coordinate subring, since $D-k+1\ge1$.
This gives both assertions of \eqref{eq:collision}.
\end{proof}

\subsection{The support and the first difference}

For two distinct indices the projected ideal is generated by
\[
 x_i^{a_j/g_{ij}}=x_j^{a_i/g_{ij}},\qquad
 g_{ij}=\gcd(a_i,a_j).
\]
Indeed, reducing the exponent of $x_i$ modulo $a_j/g_{ij}$
with this equation leaves monomials of distinct weights.
For $k>2$ these pair equations need not generate $J$, but
they still suffice to control the open torus.

\Needspace{12\baselineskip}
\begin{proof}[Proof of Theorem C]
At a field-valued point of $Z_k$ one zero coordinate
forces all the others to vanish by the pair equations.
Away from the origin all
coordinates are units. In the coordinate ring of this open
subscheme of $Z_k$, put $t=x_1/x_0$. Since $a_0=M$ and
$a_1=M+1$, their pair equation gives $x_0=t^M$ and $x_1=t^{M+1}$.
For $i\ge2$ the unit $x_i/t^{a_i}$ has powers
\[
                  M/g_{0i}\qquad\text{and}\qquad(M+1)/g_{1i}
\]
both equal to one. These exponents are coprime, so the unit is
one, even over a ring with nilpotents. The parametrization
therefore gives equality on the open torus. The origin belongs
to $X$ and $I$ is prime, whence $\sqrt J=I$.

Let $R$ be local Artinian with maximal ideal $\mathfrak m_R$.
An $R$-point centered away from the origin lies in the common
open. Otherwise each coordinate lies in $\mathfrak m_R$.
If $\mathfrak m_R^D=0$, the containment $I\subseteq\mathfrak n^D$
gives equality of the two sets of points.

For centered jets of order $r$ substitute
$x_i=\sum_{j=1}^r v_{ij}\eps^j$ into the ideals. If $r<D$,
both fibers at the origin are the whole $\A^{(k+1)r}$ as
schemes. At order $D$ the $Z_k$ fiber is still the whole
space. By \eqref{eq:collision} the $X$ fiber is defined there
by the single equation on $v_i=v_{i1}$
\begin{equation}\label{eq:first}
                v_1^D=v_0^{D-k+1}v_2\cdots v_k .
\end{equation}
In particular $x_1=\eps$ with all other coordinates zero
separates the two schemes over every extension field.

There are exactly $Q^k$ leading tuples satisfying
\eqref{eq:first} over $\F_Q$. Choose $v_0,v_2,\ldots,v_{k-1}$
freely. If the coefficient of $v_k$ is nonzero, choose $v_1$
and solve for $v_k$. Otherwise $v_1=0$ and $v_k$ is arbitrary.
This gives $Q$ completions in either case. The higher
coefficients are free, so the gap is
\[
       (Q^{k+1}-Q^k)Q^{(k+1)(D-1)}=(Q-1)Q^{(k+1)D-1}.
\]
All other centers contribute equally.
\end{proof}

For example, at $k=2$ and $D=2$ this recovers the opening
curve. At $k=3$ and $D=3$ the offsets are $0,1,16,-13$ and
$M=113$. With $x_1=\eps$ and $x_0=x_2=x_3=0$ all four triples
satisfy the projected equations modulo $\eps^4$, while
$x_1^3=x_0x_2x_3$ fails. One order later, the distinction
between tests on pairs and on triples is visible as well.
The exponents are $(113,114,129,100)$, so $x_0x_2^3=x_3^5$
is a triple equation. Modulo $\eps^5$ the tuple
$(\eps,0,\eps,0)$ violates it but passes every pair equation,
since all primitive pair exponents exceed four.

\begin{proposition}\label{prop:fixed}
For any strict closed immersion $X\subsetneq Z$ of finite type
schemes over a field $K$ there is a finite-dimensional local
Artinian $K$-algebra $R$ with $Z(R)\ne X(R)$.
\end{proposition}
\begin{proof}
Choose a closed point $z$ in the support of the nonzero defining
ideal and a nonzero germ $g$ of the ideal there. By Krull
intersection $g$ survives in $\cO_{Z,z}/\mathfrak m_z^N$ for
some $N$. This ring is Artinian with residue field finite over
$K$, hence finite dimensional over $K$. The canonical map from
the spectrum of this ring to $Z$ does not factor through $X$.
\end{proof}

The proposition allows the test algebra to depend on the
closed immersion. It does not assert that a truncated polynomial
ring in one variable always suffices. In the explicit family above
one variable does suffice, but its required truncation grows.

Theorem C rules out a uniform bound on the required nilpotence
order even among integral curves with a fixed number of blocks
and with all proper projections available.

\Needspace{27\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{99}

\raggedright
\bibitem{BJT}
T. Bogart, A. N. Jensen and R. R. Thomas,
\emph{The circuit ideal of a vector configuration},
\arxiv{math/0508628}.

\bibitem{BDP}
G. Bollen, J. Draisma and R. Pendavingh,
\emph{Algebraic matroids and Frobenius flocks},
\arxiv{1701.06384}.

\bibitem{BKreg}
S. Bouchiba and S. Kabbaj,
\emph{Regularity of tensor products of $k$-algebras},
\arxiv{1202.5615}.

\bibitem{BKdim}
S. Bouchiba and S. Kabbaj,
\emph{Embedding dimension and codimension of tensor products of algebras over a field},
\arxiv{1701.05365}.

\bibitem{CZ}
Y. Chen and H. Zuo,
\emph{On jet closures of singularities},
\arxiv{2507.05796}.

\bibitem{DEI}
T. de Fernex, L. Ein and S. Ishii,
\emph{Jet closures and the local isomorphism problem},
\arxiv{1704.07494}.

\bibitem{ES}
D. Eisenbud and B. Sturmfels,
\emph{Binomial ideals},
\arxiv{alg-geom/9401001}.

\bibitem{LangWeil}
S. Lang and A. Weil,
\emph{Number of points of varieties in finite fields},
Amer. J. Math. \textbf{76} (1954), 819--827.
\doi{10.2307/2372655}.

\bibitem{LiFound}
Y. Li,
\emph{Foundations of Projection Compatibility},
preprint (2026), \hexagon{2612.09265v1}.

\bibitem{LiDerived}
Y. Li,
\emph{Homological and Derived Projection Compatibility},
preprint (2026), \hexagon{2612.09283v1}.

\bibitem{Maddock}
Z. Maddock,
\emph{A bound on embedding dimensions of geometric generic fibers},
\arxiv{1407.2529}.

\bibitem{Mallory}
D. Mallory,
\emph{Arc closures and the local isomorphism problem},
\arxiv{1811.12577}.

\bibitem{Rosen}
Z. Rosen,
\emph{Computing algebraic matroids},
\arxiv{1403.8148}.

\bibitem{Schroer}
S. Schröer,
\emph{On fibrations whose geometric fibers are nonreduced},
\arxiv{0902.4393}.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project}, Section 10.158,
Tags \taglink{031U} and \taglink{0321}.

\end{thebibliography}
\end{document}